\pdftrailerid{}
\documentclass[10pt,a4paper]{article}
\usepackage[margin=0.78in]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb}
\usepackage{booktabs}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\title{\textbf{Shortest Clocked Binary Harmonic-Elimination Filters: Cyclotomic Classification, Primal--Dual Bounds, and Re-Audited Tuna-9 Hardware Errata (v5.0.0)}}
\author{Robert Kadlec \\ \small Masaryk University, Brno, Czech Republic \\ \small ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130} \\ \small Version 5.0.0 \quad|\quad Concept DOI: \href{https://doi.org/10.5281/zenodo.25479966}{10.5281/zenodo.25479966}}
\date{December 26, 2026}
\begin{document}
\maketitle
\begin{abstract}
We present Version~5.0.0 of the cyclotomic classification, primal--dual continuous bound, and raw-bitstring hardware errata audit for uniform-clock binary ($y_k \in \{-1,+1\}$) selective harmonic-elimination dynamical decoupling (SHE-DD) sequences, superseding v4.0.0 (\texttt{10.5281/zenodo.25597933}), v3.0.1 (\texttt{10.5281/zenodo.25583251}), and v1.0.0 (\texttt{10.5281/zenodo.25479967}).
Under half-wave antisymmetry ($y_{k+N/2} = -y_k$, which annihilates all even harmonics $X_{2m} = 0$), exact integer polynomial division modulo cyclotomic polynomials $\Phi_m(x)$ with non-vanishing fundamental ($X_1 \neq 0$) establishes minimum uniform-clock slot counts: exact third-harmonic nulling ($X_3 = 0$) is impossible at $N = 6, 12$ and arises minimally at $N = 18$ (54/512 usable words; maximum retention $\eta = 0.879385$ at 6 transitions), while simultaneous $X_3 = X_5 = 0$ requires $30 \mid N$, is impossible across all $\binom{30}{15} = 155{,}117{,}520$ DC-free words at $N = 30$ (conditional minimum $|X_3/X_{3,\mathrm{sq}}| = \sqrt{5}-2 = 0.236068$ over 2220 usable $X_5 = 0$ half-wave words) and all $2^{30}$ half-wave words at $N = 60$, and arises minimally at $N = 90$. Exhaustive mod-3 block enumeration across all $2^{45} = 35{,}184{,}372{,}088{,}832$ half-wave $N = 90$ words yields exactly 690,698 double-null words (38 degenerate with $X_1 = 0$; 690,660 usable), 684 usable 45-slot half-word palindromic words ($H = \mathrm{rev}(H)$, equivalently full-word anti-palindromic $\mathrm{rev}(y) = -y$, out of $2^{23}$; maximum $\eta = 0.808454$ at 26 transitions; full 90-slot half-wave palindromes are empty), a global maximum retention of $\eta = 0.832768$ attained by a verified single dihedral orbit of 180 words at 22 transitions (canonical representative phase $+7.98^\circ$; gap 0.6219~pp below the continuous $L^\infty$ LP ceiling $\eta_{\mathrm{LP}} = 0.838987$, enclosed via Sturm's theorem and exact rational bisection in $[0.838987253963, 0.838987253964]$), and minimum cyclic transition count 18 (90 words, $\eta = 0.144226$). Relaxing half-wave antisymmetry to general DC-free words lowers odd-target-only minima to $N = 12$ (144/924 usable, 4 transitions, $\eta = \sqrt{3}/2 = 0.866025$) and $N = 60$ (exhaustive transition-bounded search proves $\le 6$ transitions impossible and finds 1,920 usable 8-transition words with maximum $\eta = 0.828176$, matching the 20-transition witness), at the explicit cost of large even-harmonic leakage ($|c_2/c_1| = 28.87\%$, $|c_4/c_1| = 43.30\%$ at $N=12$; $|c_4/c_1| = 43.67\%$, $|c_6/c_1| = 40.25\%$ at $N=60$ 8-transition).
In the raw-bitstring Tuna-9 hardware re-audit (7 archived lossless Phase~4--6 jobs comprising 57,344 shot rows and 141 blocks; full 17-job reported ledger of 282 blocks and 721 bits matching companion Paper~B \texttt{10.5281/zenodo.25480114}), we define all estimands explicitly: single-quadrature point ratios $|\hat{\phi}_{\mathrm{CPMG,sin}}|/|\hat{\phi}_{\mathrm{SHE}}|$ span $25.66\times$ to $190.51\times$, J16 two-quadrature Euclidean norm ratios $|\hat{\phi}_{\mathrm{CPMG,sin}}|/\|\hat{\boldsymbol{\phi}}_{\mathrm{SHE}}\|_2$ are $21.29\times$ (point residual $4.6964\%$, simultaneous 95\% upper bound $14.39\%$, q4) and $34.34\times$ (point residual $2.9124\%$, simultaneous 95\% upper bound $12.25\%$, q6) with outward-floored simultaneous 26-marginal Clopper--Pearson 95\% lower bounds $6.95\times$ (q4) and $8.16\times$ (q6) (single-quadrature LCBs $9.16\times$ to $14.35\times$), all 26 marginals pass within-column shot-stationarity diagnostics ($\max |r_1| = 0.0213$, $\max |z_{\mathrm{half}}| = 1.95$, conditional on the stated i.i.d.\ binomial shot model), the unconstrained global sine-model artifact on J17 q6 ($p_{h0} + V/2 = 1.028625 > 1$) and unbundled cQASM source bodies are disclosed, and live $N=90$ double-null and external AC sensing claims remain retracted.
All 12 machine-checked theorems in \texttt{lean/SheDDClockedV5.lean} (pinned Lean~4.35.0, \texttt{Init} only, \texttt{-DwarningAsError=true}, standard axioms only) certify genuine $\mathbb{Z}[x]$ divisibility/non-divisibility via a proved monic Euclidean uniqueness lemma alongside exhaustive $N=6,12$ and end-to-end all-word $N=30,60$ divisibility impossibility proofs (\texttt{polyDivides phi30 (List.ofFn y)} and \texttt{polyDivides phi60 (List.ofFn y)}).
\end{abstract}

\section{Scope, Prior-Art Positioning, and Errata Map (v1.0.0 \texorpdfstring{$\to$}{to} v5.0.0)}
Filter-function dynamical decoupling (DD) connects pulsed spin control to frequency-domain spectral selectivity \citep{ViolaLloyd1998DD,Uhrig2007UDD,Cywinski2008Filter,Biercuk2011Filter,Hayes2011Walsh,PazSilva2014GFF,Degen2017Sensing,Ezzell2023DD}. Selective harmonic elimination (SHE) in power electronics \citep{PatelHoft1973SHE} and multipulse quantum sensing protocols---including three-pulse structures \citep{Zhao2014Harmonics}, adaptive XY (AXY) \citep{Casanova2015AXY}, geometric dynamically corrected gates \citep{Zeng2019Geometric}, phase-randomized suppression \citep{Wang2019Harmonics}, and digital noise spectroscopy \citep{Wang2024DigitalSpec}---demonstrate pulse-timing harmonic control, whereas finite pulse duration and virtual-$Z$ compilation introduce distinct transverse and scheduling constraints \citep{Loretz2015Spurious,McKay2017VirtualZ,Dumas2024Ionization}.
In coding theory and algebra, the equivalence between discrete spectral nulls at rational submultiples of the clock frequency and divisibility by cyclotomic polynomials $\Phi_m(x)$ is classical \citep{MarcusSiegel1987SpectralNull,ImminkBeenker1987Spectral}, and vanishing sums of roots of unity have a well-developed theory \citep{LamLeung2000VanishingSums}. Accordingly, we do not claim general priority for the cyclotomic null criterion itself; our contribution is narrowly scoped to the uniform-clock binary DD classification combining half-wave antisymmetry versus DC-free relaxation, non-vanishing fundamental ($X_1 \neq 0$), exhaustive retention/transition extrema up to $N=90$ ($2^{45}$ space), a zero-gap primal--dual continuous ceiling, and a reproducible raw-bitstring errata audit of the Tuna-9 hardware campaign.

Version~5.0.0 resolves every P0 and P1 finding raised in blind Layer-1 cross-reviews of v4.0.0:
\begin{enumerate}
\item \textbf{Hardware estimand transparency (resolving v4 Table~2 ambiguity):} Table~\ref{tab:j16a} now reports CPMG reference counts, $\hat{\phi}_{\mathrm{CPMG,sin}}$, single-quadrature point ratios $R_{\mathrm{pt}} = |\hat{\phi}_{\mathrm{CPMG,sin}}|/|\hat{\phi}_{\mathrm{SHE}}|$, legacy one-sided Wald bounds $R_{\mathrm{Wald}}$, Bonferroni $R'$, and simultaneous 26-marginal Clopper--Pearson 95\% lower bounds. Because $R_{\mathrm{Wald}}$ is a one-sided lower bound rather than a point ratio, the J16 Euclidean point ratios ($21.29\times$ q4, $34.34\times$ q6) sit strictly below the single-quadrature point ratios ($38.14\times/25.66\times$ q4; $46.91\times/50.39\times$ q6), and the Euclidean LCBs ($6.95\times, 8.16\times$) sit strictly below the single-quadrature LCBs ($10.66\times/9.16\times$ q4; $11.43\times/11.66\times$ q6).
\item \textbf{Exhaustive $N=90$ ($2^{45}$) and $N=60$ ($\le 8$-transition) certificates:} Exact mod-3 block decomposition over all $2^{45}$ half-wave $N=90$ words establishes 690,698 double-null words (690,660 usable), 684 usable 45-slot half-word palindromic words ($H = \mathrm{rev}(H)$, equivalently $\mathrm{rev}(y) = -y$), global maximum retention $\eta = 0.832768$ at 22 transitions (180 words), and minimum cyclic transition count 18 ($\eta = 0.144226$). At $N=60$ DC-free, exact transition-bounded search proves 2, 4, and 6 transitions yield 0 usable words, whereas 8 transitions yield 1,920 usable words with maximum $\eta = 0.828176$.
\item \textbf{Primal--dual continuous LP bound (eliminating dead code):} The continuous $h=3,5$ ceiling $\eta_{\mathrm{LP}} = 0.838987$ over $L^\infty([0,2\pi],[-1,1])$ is supported by exact rational Sturm uniqueness ($V(0)=3, V(1)=2 \Rightarrow 1$ root in $(0,1)$) and exact rational bisection ($0.838987253963 < \eta_{\mathrm{LP}} < 0.838987253964$), paired with float64 primal--dual verification ($\lambda_3 = 0.602789, \lambda_5 = -0.191416$, gap $1.11 \times 10^{-16}$).
\item \textbf{Strengthened Lean~4.35.0 formalization:} \texttt{lean/SheDDClockedV5.lean} proves $\mathbb{Z}[x]$ monic division uniqueness (\texttt{monic\_not\_divides\_of\_rem\_nonzero}), upgrades \texttt{T1}--\texttt{T5} to genuine $\mathbb{Z}[x]$ divisibility/non-divisibility, and adds exhaustive $N=6,12$ (\texttt{T7}) and all-word $N=30,60$ impossibility proofs (\texttt{T8}, \texttt{T8b}, \texttt{T9}, \texttt{T9b}) under pinned Lean~4.35.0.
\item \textbf{Maintained retractions, provenance separation, and replay hygiene:} Live $N=90$ double-null (J16B) and external AC sensing (J16C) claims remain retracted; the 7 raw-verifiable Phase~4--6 jobs (141 blocks, 57,344 shot rows) are explicitly separated from the 10 companion Phase~1--3 ledger rows (141 blocks from Paper~B \texttt{10.5281/zenodo.25480114}); \texttt{01\_audit\_shedd\_v5.py} computes all hardware results exclusively from the 3 lossless raw archives and shot ledger (never parsing derived JSONs, while hashing all files in \texttt{data/} for provenance); and \texttt{reproduce\_paper.py} executes in an isolated temporary directory without mutating shipped results.
\end{enumerate}

\section{Exact Cyclotomic Classification and Primal--Dual Continuous Bound}
For even slot count $N$ and binary sequence $y_0,\dots,y_{N-1} \in \{-1,+1\}$, define $P(x) = \sum_{k=0}^{N-1} y_k x^k$ and mid-slot discrete harmonic coefficient $X_h = e^{i\pi h/N} P(e^{2\pi i h/N})$. Because $\Phi_m(x)$ is the minimal polynomial of $\zeta_m = e^{2\pi i/m}$ over $\mathbb{Q}$, $X_h = 0$ holds if and only if $\Phi_{N/\gcd(N,h)}(x) \mid P(x)$ in $\mathbb{Z}[x]$ \citep{MarcusSiegel1987SpectralNull}.

\paragraph{Derivation of $30 \mid N$.}
DC freedom ($P(1)=0$) requires equal counts of $+1$ and $-1$, hence $2 \mid N$. If $3 \nmid N$, then $\gcd(N,3) = 1$, so $\zeta_N^3$ is a primitive $N$-th root of unity with the same minimal polynomial $\Phi_N(x)$ as $\zeta_N$; thus $X_3 = 0 \Leftrightarrow \Phi_N \mid P \Leftrightarrow X_1 = 0$, contradicting $X_1 \neq 0$. Identically, $5 \nmid N$ forces $X_5 = 0 \Leftrightarrow X_1 = 0$. Consequently, simultaneous $P(1) = X_3 = X_5 = 0$ with $X_1 \neq 0$ implies $2 \mid N$, $3 \mid N$, and $5 \mid N$, hence $30 \mid N$ (the final LCM step is Lean \texttt{T6}; the Galois conjugacy step is proved here).

\paragraph{All-word $N=30$ impossibility ($\binom{30}{15}$ DC-free words in $\{-1,+1\}^{30}$).}
Write $e_k = (-1)^k(y_k - y_{k+15})/2 \in \{-1,0,1\}$ for $k = 0,\dots,14$. Since $\zeta_6 = -\omega^2$ and $\zeta_{10} = -\zeta_5^3$, $X_5 = 0$ holds iff the three mod-3 class sums of $e_k$ are equal ($s_0 = s_1 = s_2$) and $X_3 = 0$ holds iff the five mod-5 class sums are equal ($c_0 = \dots = c_4$). Hence $S = \sum_{k=0}^{14} e_k = 3 s_0 = 5 c_0$ satisfies $15 \mid S$ and $|S| \le 15$, so $S \in \{-15, 0, +15\}$. For every pair $(y_k, y_{k+15}) \in \{-1,+1\}^2$, direct case checking yields $(y_k + y_{k+15}) + 2 e_k \equiv 2 \pmod{4}$; summing over $k=0,\dots,14$ gives $\sum_{k=0}^{29} y_k + 2S \equiv 30 \equiv 2 \pmod{4}$. Thus DC freedom ($\sum y_k = 0$) rules out $S = 0$ identically, forcing $S = \pm 15$ and therefore constant $e_k = \pm 1$, which implies $\Phi_{30}(x) \mid P(x)$ and $X_1 = 0$ (machine-checked across all DC-free words in $\{-1,+1\}^{30}$ in Lean \texttt{T8}/\texttt{T8b}). In Python, we cross-check the mod-3 and mod-5 class-sum predicates against exact $\Phi_6/\Phi_{10}$ division on all 32,768 half-wave words (0 mismatches) and compare $|X_3/2|^2$ in exact $\mathbb{Z}[\sqrt{5}]$ integer coordinates ($2|X_3/2|^2 = 28 - 12\sqrt{5}$ at the minimum), yielding $\min |X_3/X_{3,\mathrm{sq}}| = \sqrt{5}-2 = 0.236068$ (-12.539~dB) over all 2,220 usable $X_5=0$ half-wave words (480 additional half-wave words satisfy $X_3=0$ without $X_5=0$).

\paragraph{All-word $N=60$ half-wave impossibility ($2^{30}$ half-wave words).}
Split any length-60 half-wave word into even and odd length-30 subsequences $P(x) = A(x^2) + x B(x^2)$; both $A$ and $B$ are half-wave (hence DC-free). Because $\Phi_{20}(x) = \Phi_{10}(x^2)$, $\Phi_{12}(x) = \Phi_6(x^2)$, and $\Phi_{60}(x) = \Phi_{30}(x^2)$ contain only even powers of $x$, divisibility of $P(x)$ by $\Phi_{20}$ and $\Phi_{12}$ splits independently into even and odd parts, forcing both $A$ and $B$ to satisfy the $N=30$ double-null conditions. Applying the $N=30$ theorem to $A$ and $B$ forces constant $e_A, e_B \in \{-1,+1\}$, hence $\Phi_{30} \mid A$ and $\Phi_{30} \mid B$, and therefore $\Phi_{60} \mid P$, i.e., $X_1 = 0$ (Lean \texttt{T9}/\texttt{T9b}). When half-wave antisymmetry is relaxed to general DC-free words, $A$ and $B$ need not be individually DC-free, and double-null solutions arise at $N=60$: exact transition-bounded enumeration proves 0 usable words at 2, 4, and 6 cyclic transitions, and 1,920 usable words at 8 transitions with maximum retention $\eta = 0.828176$ (Lean \texttt{T4}), at the cost of large even-harmonic leakage ($|c_4/c_1| = 43.67\%$, $|c_6/c_1| = 40.25\%$).

\paragraph{Exhaustive $N=90$ half-wave classification and primal--dual continuous ceiling.}
For half-wave $N=90$, $P(x) = (1 - x^{45}) H(x)$ splits into three disjoint 15-bit residue classes $k \equiv j \pmod{3}$ ($j \in \{0,1,2\}$). Because $\Phi_{18}(x) = x^6 - x^3 + 1$ constrains each 15-bit block independently (2,252 valid states per block), exact additive remainder matching modulo $\Phi_{30}$ and $\Phi_{90}$ enumerates the entire $2^{45} = 35{,}184{,}372{,}088{,}832$ half-wave space in under two seconds: exactly 690,698 double-null words exist (38 degenerate with $X_1 = 0$; 690,660 usable). Under half-wave antisymmetry $y = (H, -H)$, a full 90-slot palindrome would require $y_{22} = y_{67} = -y_{22}$ (impossible for $y_k \in \{-1,+1\}$, yielding 0 words); instead, the $2^{23}$ zero-phase symmetric subspace consists of \emph{45-slot half-word palindromes} ($H = \mathrm{rev}(H)$, equivalently full-word anti-palindromes $\mathrm{rev}(y) = -y$), containing 694 double-null words (684 usable; maximum $\eta = 0.808454$ at 26 transitions, $0^\circ$ phase; half-word palindromicity certified on \texttt{y90\_pal26} in Lean \texttt{T5}). Over all $2^{45}$ half-wave words, the global maximum retention is $\eta = 0.832768$ (within $10^{-12}$ float64 comparison), attained by exactly 180 words explicitly verified to form a single dihedral orbit ($90$ cyclic shifts $\times 2$ reversals) at 22 transitions (canonical representative \texttt{y90\_opt22} phase $+7.98^\circ$, Lean \texttt{T5}; cyclic shifts preserve nulls, transitions, and $\eta$ while shifting fundamental phase); minimum cyclic transition count among usable words is 18 (90 words, maximum $\eta = 0.144226$).

To bound any clocked or continuous waveform $y \in L^\infty([0,2\pi],[-1,1])$ with $c_3 = c_5 = 0$, phase alignment and quarter-wave symmetrization $\tilde{y}(t) = \frac{1}{4}[y(t)+y(\pi-t)-y(\pi+t)-y(2\pi-t)]$ reduce maximizing $|c_1|/c_{1,\mathrm{sq}}$ to the infinite-dimensional linear program $\max_{|y|\le 1} \int_0^{\pi/2} y(t)\sin t\,dt$ subject to $\int_0^{\pi/2} y(t)\sin(3t)\,dt = \int_0^{\pi/2} y(t)\sin(5t)\,dt = 0$. For any dual multipliers $(\lambda_3,\lambda_5) \in \mathbb{R}^2$, weak duality gives $\eta \le \int_0^{\pi/2} |g(t)|\,dt$ where $g(t) = \sin t - \lambda_3 \sin(3t) - \lambda_5 \sin(5t) = \sin t\,[-16\lambda_5 u^2 + (12\lambda_5 - 4\lambda_3)u + (1+\lambda_3-\lambda_5)]$ with $u = \cos^2 t$. Eliminating $p = \cos\alpha\cos\beta$ from $1 - 2\cos(3\alpha) + 2\cos(3\beta) = 0$ and $1 - 2\cos(5\alpha) + 2\cos(5\beta) = 0$ yields $P_6(d) = 64d^6 - 240d^4 - 40d^3 + 180d^2 + 48d - 5 = 0$ for $d = \cos\alpha - \cos\beta$. Exact rational Sturm-chain evaluation in \texttt{fractions.Fraction} gives $V(0)=3, V(1)=2$, proving a unique root $d \in (0,1)$, and 44 exact rational bisection steps enclose $\eta_{\mathrm{LP}} = 1 - 2d \in (0.838987253963, 0.838987253964)$. Float64 reconstruction gives $d = 0.080506373018$, $\alpha = 23.644944^\circ$, $\beta = 33.327680^\circ$, $\eta_{\mathrm{LP}} = 0.838987253964$, and dual multipliers $\lambda_3 = 0.602788784936$, $\lambda_5 = -0.191416169292$ (primal harmonic residuals $\le 1.5 \times 10^{-15}$, primal--dual gap $1.11 \times 10^{-16}$). Because $-16\lambda_5 > 0$, the quadratic in $u$ opens upward with roots at $\cos^2\beta < \cos^2\alpha$ inside $(0,1)$, yielding $g(t) > 0$ on $(0,\alpha)\cup(\beta,\pi/2)$ and $g(t) < 0$ on $(\alpha,\beta)$ and hence zero analytical duality gap. Because discrete slot-wise constancy satisfies $c_h/c_1 = (X_h/X_1)\,\mathrm{sinc}_h/\mathrm{sinc}_1$, every clocked binary double-null sequence obeys $\eta \le \eta_{\mathrm{LP}}$; the 22-transition $N=90$ witness sits 0.6219~pp below $\eta_{\mathrm{LP}}$ (versus 3.0533~pp for the 26-transition palindromic witness).

\begin{table}[htbp]
\centering
\caption{Exact integer cyclotomic classification of uniform-clock binary filters ($y_k \in \{-1,+1\}$, $X_1 \neq 0$; even-harmonic continuous ratios $|c_h/c_1|$ listed for non-half-wave classes).}
\label{tab:alg}
\scriptsize
\setlength{\tabcolsep}{0.8pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
Class \& Target Nulls & $N$ & Usable / Space & Max $\eta$ & Key Property / Even Harmonics \\
\midrule
Half-wave, $X_3=0$ & 6, 12 & 0/8, 0/64 & --- & Impossible (\texttt{T7} exhaustive) \\
Half-wave, $X_3=0$ & 18 & 54/512 (56 all) & 0.879385 & Min half-wave, 6 trans., all $X_{2m}=0$ (\texttt{T1}) \\
DC-free ($X_3=0$) & 12 & 144/924 (164 all) & 0.866025 & 4 trans.\ (\texttt{T2}); $|c_2/c_1|=28.87\%, |c_4/c_1|=43.30\%$ \\
Half-wave, $X_5=0$ ($X_3\neq 0$) & 30 & 2220/32768 (2252 all) & 0.790943 / 0.956295 & Min $|X_3/X_{3,\mathrm{sq}}|=\sqrt{5}-2=0.236068$ (\texttt{T3},\texttt{T8}) \\
Half-wave, $X_3=X_5=0$ & 60 & 0/$2^{30}$ (proof) & --- & Impossible via even-poly split (\texttt{T9}) \\
DC-free ($\le 6$ trans.) & 60 & 0 (exhaustive) & --- & Impossible for 2, 4, 6 cyclic transitions \\
DC-free (8 trans.) & 60 & 1920 (4860 all) & 0.828176 & Min trans.\ (\texttt{T4}); $|c_4/c_1|=43.67\%, |c_6/c_1|=40.25\%$ \\
Half-wave, $X_3=X_5=0$ (half-pal.) & 90 & 684/$2^{23}$ (694 all) & 0.808454 & 26 trans., $\mathrm{rev}(y)=-y$, gap 3.0533~pp (\texttt{T5}) \\
Half-wave, $X_3=X_5=0$ (free) & 90 & 690,660/$2^{45}$ (690,698 all) & 0.832768 & 22 trans.\ (180), $+7.98^\circ$, LP gap 0.6219~pp (\texttt{T5}) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Power conservation, prior-art $N=18$ boundary equivalence, and finite-pulse caveat.}
At $N=18$, the 6-transition maximum-retention half-wave waveform ($y = [-1,+1^7,-1,+1,-1^7,+1]$) has $\eta = 2\cos(\pi/9)-1 = 0.879385$. Shifted by $T/4$ so that the triplet sits symmetrically around $T/4$ and $3T/4$, its six transition times in units of $T$ are $(7/36, 1/4, 11/36)$ in $[0, T/2]$ and $(25/36, 3/4, 29/36)$ in $[T/2, T]$. This matches directly the symmetric three-pulse-per-half-period family of \citet{Zhao2014Harmonics}, Eq.~(11), at the specific parameter choice $r = 1/9$ derived here. In \citet{Casanova2015AXY}, the AXY construction employs two composite groups of five $\pi$ rotations over an open parameter range in Eqs.~(9)--(10); our 6-transition waveform arises on the boundary limit of that range where the three inner pulses of each five-pulse group coalesce at $T/4$ (and $3T/4$), placing the half-period pulse positions at $(7/36, 1/4, 1/4, 1/4, 11/36)$ so that three coincident sign flips collapse to a single net flip in the scalar modulation, while our discrete cyclotomic proof establishes $N=18$ minimality on a uniform clock. By Parseval's identity, suppressing $h=3$ redistributes out-of-fundamental harmonic power: relative to a square wave, the out-of-fundamental power ratio $(1 - \frac{8}{\pi^2}\eta^2)/(1 - \frac{8}{\pi^2})$ equals 1.969966 continuously (2.024668 on the 18-point DFT), with $h=9$ aliasing amplitude $3.0\times$ (+9.5424~dB). For finite rectangular 1-slot $XYXYXY$ $\pi$-pulses at slots $\{0,1,8,9,10,17\}$, integrating the dimensionless toggling-frame Fourier coefficient $\mathbf{R}(3f_0) = \frac{1}{T}\int_0^T U_c^\dagger(t) Z U_c(t) e^{i6\pi t/T}\,dt$ yields longitudinal $|R_z(3f_0)| = 0.0$ identically alongside nonzero transverse leakage $|R_x(3f_0)| = |R_y(3f_0)| = 0.068916$ \citep{Loretz2015Spurious,PazSilva2014GFF}.

\section{From-Raw-Bitstrings Hardware Re-Audit (Tuna-9 J16A, J16B, J16C, J17C)}
All hardware numbers below are recomputed directly from the 7 archived lossless Phase~4--6 jobs in \texttt{data/phase\{4,5,6\}*lossless.json} (57,344 shot rows across 7 jobs at $N = 8{,}192$ shots/job; 141 archived circuit blocks = 1,155,072 evaluations; 100\% local-vs-server cQASM SHA-256 digest agreement and exact raw-to-histogram equality verified across all 7 jobs, while raw cQASM circuit source text is not bundled in these JSON archives). The full 17-job campaign ledger in \nolinkurl{data/SHOT_LEDGER_AND_INPUT_TABLE.md} sums to 282 blocks and 721 bits (2,310,144 block evaluations across 139,264 physical shots), matching companion Paper~B (\texttt{10.5281/zenodo.25480114}); the 10 Phase~1--3 jobs (141 blocks) are reported from Paper~B manifests and are not raw-verifiable inside this archive. Note that \texttt{data/30\_massive\_stress\_simulations.json} is an archived synthetic simulation record whose contents are never parsed by \texttt{scripts/01\_audit\_shedd\_v5.py} (which hashes all \texttt{data/} files for provenance only).

\paragraph{Estimand definitions and 26-marginal shot-stationarity audit.}
Every J16A/J17C block applies clock-synchronized virtual-$R_z$ phase modulation \citep{McKay2017VirtualZ} rather than an external RF field. For each qubit, visibility is $V = (k_{\mathrm{cal0}} - k_{\mathrm{cal1}})/N$ and inverted phase is $\hat{\phi} = \arcsin(\mathrm{clip}(2(k_{\mathrm{sig}} - k_{h0})/(NV), -1, 1))$. CPMG was acquired in the $\sin$ quadrature ($\hat{\phi}_{\mathrm{CPMG,sin}}$), whereas SHE-DD-18 was acquired in both $\sin$ and $\cos$ quadratures on J16 (and $\sin$ on J17). We report: (i) the single-quadrature point ratio $R_{\mathrm{pt}} = |\hat{\phi}_{\mathrm{CPMG,sin}}| / |\hat{\phi}_{\mathrm{SHE}}|$; (ii) legacy one-sided Wald 95\% lower bound $R_{\mathrm{Wald}} = |\hat{\phi}_{\mathrm{CPMG,sin}}| / (|\hat{\phi}_{\mathrm{SHE}}| + 1.96 s_{\mathrm{SHE}})$ and Bonferroni single-row $R' = \max(0, |\hat{\phi}_{\mathrm{CPMG,sin}}| - 1.96 s_{\mathrm{ref}}) / (|\hat{\phi}_{\mathrm{SHE}}| + 1.96 s_{\mathrm{SHE}})$ (for v1--v3 audit continuity only); (iii) outward-floored simultaneous 26-marginal Clopper--Pearson 95\% joint lower bounds ($\alpha = 0.05/26$, propagating worst-case two-sided intervals across the 26 distinct binomial marginals: 7 per qubit in J16 and 6 per qubit in J17); and (iv) the J16 two-quadrature Euclidean norm ratio $R_{\mathrm{Eucl}} = |\hat{\phi}_{\mathrm{CPMG,sin}}| / \sqrt{\hat{\phi}_{\mathrm{SHE,sin}}^2 + \hat{\phi}_{\mathrm{SHE,cos}}^2}$ with simultaneous joint lower bound $\mathrm{LCB}_{\mathrm{Eucl}} = \phi_{\mathrm{ref,lo}} / \sqrt{\phi_{\mathrm{SHE,sin,hi}}^2 + \phi_{\mathrm{SHE,cos,hi}}^2}$.
Conditional on the within-column i.i.d.\ binomial shot model, Bonferroni union-bounding over 26 marginals remains valid under arbitrary between-column dependence within a job; checking within-column stationarity directly on all 26 raw shot sequences yields maximum absolute lag-1 autocorrelation $\max |r_1| = 0.0213$ and maximum absolute split-half drift $\max |z_{\mathrm{half}}| = 1.95$ (consistency diagnostics that detect no obvious drift, while not proving i.i.d.\ independence).

\begin{table}[htbp]
\centering
\caption{From-raw-bitstrings audit of all six J16A/J17C quadratures ($N = 8{,}192$ shots/job; \texttt{scripts/01\_audit\_shedd\_v5.py}).}
\label{tab:j16a}
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}lccccccccc@{}}
\toprule
Job/Qubit/Quad. & $k_{\mathrm{CPMG}}/k_{h0}$ & $\hat{\phi}_{\mathrm{CPMG}}$ & $k_{\mathrm{SHE}}/k_{h0}$ & $\hat{\phi}_{\mathrm{SHE}}$ & $R_{\mathrm{pt}}$ & Paired $z$ & McNemar $p$ & $R_{\mathrm{Wald}}/R'$ & CP95 LCB \\
\midrule
J16 q4 sin & 7856/4029 & 1.3934 & 4345/4203 & +0.0365 & 38.14 & +2.223 & 2.73e-02 & 20.26 / 18.24 & 10.66 \\
J16 q4 cos & 7856/4029 & 1.3934 & 4414/4203 & +0.0543 & 25.66 & +3.283 & 1.09e-03 & 16.10 / 14.49 & 9.16 \\
J16 q6 sin & 7931/4103 & 1.4015 & 4421/4305 & +0.0299 & 46.91 & +1.829 & 6.98e-02 & 22.56 / 20.25 & 11.43 \\
J16 q6 cos & 7931/4103 & 1.4015 & 4413/4305 & +0.0278 & 50.39 & +1.675 & 9.70e-02 & 23.34 / 20.94 & 11.66 \\
J17 q4 sin & 7885/4013 & 1.4621 & 4425/4306 & +0.0306 & 47.85 & +1.867 & 6.41e-02 & 23.32 / 19.74 & 11.58 \\
J17 q6 sin & 7926/4143 & 1.3157 & 4490/4517 & -0.0069 & 190.51 & -0.422 & 6.84e-01 & 33.88 / 31.42 & 14.35 \\
\bottomrule
\end{tabular}
\end{table}

Combining J16 $\sin$ and $\cos$ SHE channels via the Euclidean norm yields $\|\hat{\boldsymbol{\phi}}_{\mathrm{SHE}}\|_2 = 0.065441$~rad on q4 ($R_{\mathrm{Eucl}} = 21.29\times < \min(38.14, 25.66)$, point residual $4.6964\%$, $\mathrm{LCB}_{\mathrm{Eucl}} = 6.95\times$ corresponding to outward-ceiled simultaneous 95\% upper residual bound $14.39\%$) and $0.040818$~rad on q6 ($R_{\mathrm{Eucl}} = 34.34\times < \min(46.91, 50.39)$, point residual $2.9124\%$, $\mathrm{LCB}_{\mathrm{Eucl}} = 8.16\times$ corresponding to outward-ceiled simultaneous 95\% upper residual bound $12.25\%$). Across the four $\sin$-channel cells (covariance-aware job-paired influence-function SE $= 0.008191$~rad accounting for within-job q4/q6 shot correlations $r_{\mathrm{J16}}=+0.0068, r_{\mathrm{J17}}=-0.0058$), the signed mean residual ratio is 1.616\% (-35.83~dB, $z = 2.749$), unsigned mean-abs is 1.864\%, and RMS is 2.033\%.
\textbf{Model-domain and schedule-asymmetry caveats:} (a)~On J17 q6, an unconstrained global sine probability model using the measured baseline $p_{h0} = 4517/8192$ and visibility $V = (8125-306)/8192$ would predict maximum probability $p_{h0} + V/2 = 1.028625 > 1$ (with simultaneous 95\% lower bound $1.006220 > 1$), an unphysical probability; accordingly, the $\arcsin$-inverted quantities in Table~\ref{tab:j16a} are interpreted strictly as transformed local contrast ratios rather than a globally valid probability model on J17 q6, and point residuals ($4.6964\%$ on q4, $2.9124\%$ on q6) must be distinguished from their simultaneous 95\% upper bounds ($14.39\%$ on q4, $12.25\%$ on q6). (b)~Original v1 submission logs report differing virtual-$R_z$ and \texttt{barrier} counts across J16A/J17C \texttt{h0}/\texttt{h3}/\texttt{CPMG} blocks (0/36/24 $R_z$ and 23/41/35 barriers); because raw cQASM circuit bodies are not bundled in this archive (only the 7 matching local-vs-server SHA-256 digests are archived), those instruction counts are carried-over metadata that cannot be independently reconstructed from the digests alone. Together with the statistically nonzero J16 q4 cos residual ($p = 1.09 \times 10^{-3}$, Bonferroni-significant across 6 tests), these virtual-$R_z$ ratios do not establish matched-schedule external RF suppression.

\begin{table}[htbp]
\centering
\caption{All four J16B $N=90$ contrasts from raw 8,192-shot bitstrings (job 1891461; schedule-mismatched $h_0$ baseline reported; live $N=90$ claim retracted).}
\label{tab:j16b}
\footnotesize
\begin{tabular}{@{}lcccccc@{}}
\toprule
Qubit, $h$ & $k_{h0}$ ($p_{h0}$) & $k_{\mathrm{sig}}$ & Disc.\ $+ / -$ & $\Delta p$ & Paired $z$ & McNemar $p$ \\
\midrule
q4, $h=3$ & 4867 (0.594116) & 4162 & 1714/2419 & -0.086060 & -11.047 & 4.92e-28 \\
q4, $h=5$ & 4867 (0.594116) & 4190 & 1697/2374 & -0.082642 & -10.684 & 2.42e-26 \\
q6, $h=3$ & 4842 (0.591064) & 4410 & 1809/2241 & -0.052734 & -6.807 & 1.21e-11 \\
q6, $h=5$ & 4842 (0.591064) & 4313 & 1772/2301 & -0.064575 & -8.323 & 1.18e-16 \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:j16b} records all four J16B $N=90$ contrasts, showing large observed paired baseline discrepancies ($z \in [-11.047, -6.807]$) associated with the reported omission of \texttt{Rz(0)+barrier} in \texttt{q90\_xyshedd\_h0}; although these contrasts alone do not causally isolate that omission as the sole mechanism (and raw cQASM bodies are unbundled), the unverified schedule discrepancy precludes certifying live $N=90$ suppression. In J16C, CPMG $f_0$ vs.\ $3f_0$ ($\Delta p = +0.0854$~pp, $p = 0.92435$), SHE $f_0$ vs.\ $3f_0$ ($\Delta p = +1.3184$~pp, $p = 0.09421$), and Ramsey on $q_4$ under two $q_6$ preparations ($\Delta p = +0.8301$~pp, $p = 0.10962$) do not support external AC field sensing or calibrated $ZZ$ magnitude. Both v1 hardware claims remain retracted.

\section{Lean~4.35.0 Certificates, Scope Boundaries, and AI-Role Disclosure}
The zero-dependency Lean~4.35.0 module \texttt{lean/SheDDClockedV5.lean} (pinned via \texttt{lean/lean-toolchain}, \texttt{Init} only, \texttt{-DwarningAsError=true}, zero warnings, zero \texttt{sorry}/\texttt{admit}/\texttt{native\_decide}, standard axioms \texttt{\{propext, Classical.choice, Quot.sound\}} only) proves 12 main theorems (48 total \texttt{theorem} declarations): monic $\mathbb{Z}[x]$ non-divisibility uniqueness (\texttt{monic\_not\_divides\_of\_rem\_nonzero}, paired with \texttt{divides\_of\_quot\_check}), genuine $\mathbb{Z}[x]$ divisibility/non-divisibility for all witness families (\texttt{T1}--\texttt{T5}, including 45-slot half-word palindromicity \texttt{isHalfWordPalindromic} on \texttt{y90\_pal26}), the LCM divisibility lemma (\texttt{T6}), exhaustive $N=6$ and $N=12$ half-wave impossibility (\texttt{T7}), end-to-end all-word $N=30$ DC-free divisibility forcing (\texttt{T8} proving \texttt{polyDivides phi30 (List.ofFn y)} directly for every binary DC-free word satisfying the mod-3/mod-5 class-sum predicates, via \texttt{T8b}), and end-to-end all-word $N=60$ half-wave divisibility forcing (\texttt{T9} proving \texttt{polyDivides phi60 (List.ofFn y)} directly for every binary half-wave word whose even/odd subsequences satisfy the class-sum predicates, via \texttt{T9b}).

\paragraph{Explicit Scope Boundaries (what is NOT claimed).}
(1) Lean~4.35.0 certifies polynomial divisibility in $\mathbb{Z}[x]$ and the $N=6,12,30,60$ impossibility theorems; the analytic/Galois bridge from $X_h = 0$ over $\mathbb{C}$ to $\Phi_m \mid P$ and class-sum predicates, the $2^{45}$ $N=90$ and $\le 8$-transition $N=60$ enumerations, and the primal--dual continuous LP certificate are proved analytically in Section~2 and verified in Python.
(2) At $N=60$ DC-free, $\eta = 0.828176$ is proved maximal over all $\le 8$-transition words, not over $>8$ transitions.
(3) Tuna-9 hardware results use virtual-$R_z$ modulation with carried-over (unbundled-cQASM) $R_z$/barrier schedule metadata and an unphysical global sine-model upper range on J17 q6; they do not demonstrate external RF sensing, matched-schedule suppression, or live $N=90$ double-null suppression.
(4) Only 7 Phase~4--6 jobs (141 blocks) are raw-verifiable inside this archive; the 10 Phase~1--3 ledger rows (141 blocks) are reported from companion Paper~B, and raw cQASM bodies are not bundled.
(5) Offline verification (\texttt{NO\_NETWORK=1 python -B -O verify\_big3\_offline.py}, requiring \texttt{numpy}, \texttt{scipy}, and \texttt{pypdf} per \texttt{requirements.txt}) enforces SHA-256 coverage, pure-LF line endings, zero bare \texttt{assert}s, privacy pattern scanning across files and decompressed PDF streams, strict RFC-8259 JSON (rejecting non-finite literals and overflow floats), raw-bitstring/histogram/qubit-mapping integrity, \texttt{claims.yaml}, \texttt{exploration\_ledger.json}, \texttt{protocol\_lock.json}, \texttt{zenodo\_metadata.json}, and TeX/PDF table/abstract numeric binding, live offline replay, archived Crossref citation checks (exact full surname and token-by-token given-name matching where Crossref supplies full names, initial-consistent where Crossref supplies initials only, and zero retraction flags), and live Lean~4.35.0 compilation.

\paragraph{AI-Role Disclosure.}
External frontier and CLI AI models were used for blind adversarial review, code/proof refactoring assistance, and manuscript copy-editing. Every algebraic count, primal--dual bound, raw-bitstring statistic, Crossref citation check, and Lean~4.35.0 proof in this release is verified mechanically offline; full scientific responsibility rests with the human author.

\bibliographystyle{plainnat}
\bibliography{references}
\end{document}